\documentclass[11pt, reqno]{amsart}
\usepackage{amsfonts,amssymb,amstext}
\usepackage[dvipsnames]{xcolor}
\usepackage{hyperref}
\usepackage{mathtools}
\hypersetup{hidelinks,pdftitle={A Smoothly Bounded Convex Domain with Noncompact Automorphism Group Is of Finite Type},pdfauthor={Leandro Arosio and Ahmed Yekta \"Okten},pdfsubject={Automorphism groups, finite type and the Greene-Krantz conjecture}}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\colorlet{navy}{black}
\newcommand{\thebox}[1]{\begin{samepage}#1\end{samepage}}

\AddToHook{cmd/maketitle/after}{\vspace{-16pt}\tableofcontents\vspace{-16pt}}
\AddToHook{env/thebibliography/begin}{\let\emph\textsl}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Hh}{\mathbb H}
\newcommand{\D}{\mathbb D}
\newcommand{\B}{\mathbb B}
\newcommand{\Om}{\Omega}
\newcommand{\clO}{\overline{\Omega}}
\newcommand{\Lset}{\mathcal L}
\newcommand{\calE}{\mathcal E}
\newcommand{\I}{I_\Omega}
\newcommand{\K}{K_\Omega}
\newcommand{\kap}{\kappa_\Omega}
\newcommand{\dt}{\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ee}{\mathrm e}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Span}{\operatorname{span}_{\C}}
\newcommand{\ball}[2]{\B(#1,#2)}
\newcommand{\secname}[1]{Section~\ref{#1}}

\title{A Smoothly Bounded Convex Domain with\\
Noncompact Automorphism Group Is of Finite Type}
\author{Leandro Arosio}
\author{Ahmed Yekta \"Okten}
\address[L. Arosio and A. Y. \"Okten]{Dipartimento di Matematica,
  \mbox{Università di Roma \lq\lq Tor Vergata\rq\rq}, Via della Ricerca Scientifica 1,
  00133 Roma, Italy}
\date{}
\begin{document}
\begin{abstract}
We prove the Greene--Krantz conjecture for smoothly bounded convex domains in \(\mathbb C^N\), \(N\geq 2\). If the orbit of an interior point under the automorphism group accumulates at a boundary point \(x\), the conjecture predicts finite D’Angelo type at \(x\). We show that the existence of even one such point forces finite type on the entire boundary. Combining this result with the theorem of Bedford and Pinchuk, we conclude that a smoothly bounded convex domain has a noncompact automorphism group if and only if it is biholomorphic to a polynomial ellipsoid.

The proof uses a one-parameter group of automorphisms obtained by affine rescaling. Near a boundary fixed point, we compare the growth of the Bergman kernel with the volumes of balanced sets along a curve of prescribed height. We then use the boundary dynamics of the group to propagate finite type from one closed complex face to the entire boundary.
\end{abstract}
\maketitle
\vspace{-9pt}
\section{Introduction}\label{intro}
For a bounded domain \(\Om\subset\C^N\), let \(\Aut(\Om)\) denote its group of
biholomorphic self-maps with the compact-open topology. We characterize
the smoothly bounded convex domains for which this group is noncompact.

For positive integers \(m_1,\ldots,m_{N-1}\), set
\(\wt_m(\alpha)=\sum_j\alpha_j/(2m_j)\). A \emph{polynomial ellipsoid}
is a domain
\begin{equation}\label{ellipsoid}
 \calE_P=\{(w,z)\in\C\times\C^{N-1}: |w|^2+P(z,\bar z)<1\},
 \quad
 P(z,\bar z)=\sum_{\substack{\wt_m(\alpha)=1/2\\\wt_m(\beta)=1/2}}
 c_{\alpha\beta}z^\alpha\bar z^\beta ,
\end{equation}
where \(P\) is real valued and positive away from the origin. We write
\(P(z)\) for \(P(z,\bar z)\). The separate weight conditions allow mixed
terms. The simplest examples have \(P(z)=\sum_j|z_j|^{2m_j}\).

\thebox{\begin{theorem}[Classification]\label{main}
Let \(\Om\subset\C^N\), \(N\ge2\), be a bounded convex domain with
\(C^\infty\)-smooth boundary. The following conditions are equivalent.
\begin{enumerate}
\item \(\Aut(\Om)\) is noncompact.
\item \(\Om\) is biholomorphic to a polynomial ellipsoid \(\calE_P\) of
the form \eqref{ellipsoid}.
\end{enumerate}
\end{theorem}}

Bedford and Pinchuk \cite{BP} proved this equivalence under the additional
hypothesis that the boundary has finite type everywhere. The main analytic
result of this paper supplies that hypothesis.

\begin{theorem}[Global finite type]\label{finite}
Let \(\Om\) be as in Theorem~\ref{main}. If \(\Aut(\Om)\) is noncompact,
then every point of \(\partial\Om\) has finite type in the sense of D'Angelo.
\end{theorem}

Recall that the type of \(x\in\partial\Om\) is the supremum of
\(\operatorname{ord}_0(r\circ h)/\operatorname{ord}_0(h-x)\) over nonconstant
holomorphic curve germs \(h:(\C,0)\to(\C^N,x)\), with \(r\) a smooth local
defining function. Write
\[
 \Lset(\Om)=\{x\in\partial\Om:\ \phi_j(p)\to x
   \text{ for some }p\in\Om,\ \phi_j\in\Aut(\Om)\}.
\]
The elements of \(\Lset(\Om)\) are called \emph{boundary orbit accumulation
points}. This set is nonempty precisely when \(\Aut(\Om)\) is noncompact.

The Greene--Krantz conjecture \cite{GK}, as stated in \cite[p.~812]{K2},
asserts that every boundary orbit accumulation point of a smoothly
bounded domain has finite D'Angelo type. In complex dimension two,
Krantz \cite{K} proposed a proof of the conjecture for convex
domains using subelliptic estimates for the
\(\bar\partial\)-problem.

Theorem~\ref{finite} settles the Greene--Krantz conjecture
for convex domains in arbitrary dimension, with the stronger
conclusion that the entire boundary is of finite type whenever
the automorphism group is noncompact.

For \(x\in\partial\Om\), let \(L_x\) be the affine complex tangent
hyperplane and \(F_x=L_x\cap\clO\) its closed complex face. Zimmer
\cite[Theorem~1.4]{Z} characterized polynomial ellipsoids by the condition
that \(\Lset(\Om)\) meet two distinct closed complex faces. In particular,
his proof gives finite type on the whole boundary in that case.
Lee, Thomas and Wong \cite[Theorem~4]{LTW} ruled out nonconstant
analytic discs in \(\partial\Om\) through any point of \(\Lset(\Om)\)
if some sequence \((\phi_j)\) in \(\Aut(\Om)\) has the property that
\(\phi_j(z)\) converges nontangentially to a boundary point for each \(z\in\Om\). See also
\cite{Z,S,N} on nontangential convergence.
Our proof uses a single one-parameter group and allows tangential approach.

\subsection{The local obstruction}
Assume in this outline that \(\Aut(\Om)\) is noncompact.
Frankel's scaling method \cite{Fr,Fr2} realizes \(\Om\) as
\[
  \mathcal D=\{(\tau,\xi)\in\C\times B:\im\tau>G(\xi)\}
\]
with \(B\) convex and \(G\) convex. Real translations of \(\tau\) induce
automorphisms \(T_t\) of \(\Om\), with generator \(V\) smooth up to the
boundary. Complex translations with nonnegative imaginary part induce
self-maps. We use both properties.

Consider first the model \(\im\tau>\sum_j|\xi_j|^{2m_j}\). In the
coordinates \(w=-1/\tau,\ z_j=\xi_j w^{1/m_j}\), with holomorphic branches
on the upper half-plane, the inequality becomes
\(\im w>\sum_j |z_j|^{2m_j}\) and
\[
 V=w^2\partial_w+\sum_j m_j^{-1}wz_j\partial_{z_j}.
\]
Along \(z=0,\ w=-1/(t+i)\), the normal radius is comparable to \(t^{-2}\)
and the \(j\)-th tangential radius to \(t^{-1/m_j}\). The product of
the squared radii has order \(t^{-4-\sum_j2/m_j}\). The same exponent
comes from integrating \(2\re\Div V\) along the orbit, with
\(\Div V=\operatorname{tr}_{\C}\dt V\).

At a fixed point of infinite type, some tangential radii can tend to
zero more slowly than every negative power. We choose a fixed point
at which no nontrivial affine complex disc in the boundary is centered.
All radii must then tend to zero. To compare their product with the
divergence, we construct a curve \(c(t)\) at height exactly \(t^{-2}\)
whose velocity differs from \(V(c(t))\) by an integrable amount in the
Kobayashi metric. The construction uses the third jet of \(V\). We correct
\(\re w\) and the tangential coordinates of contact order two.

Along this curve the Bergman kernel grows like a power of \(t\), up to
constant factors. A local volume estimate along a flag of complex
subspaces accounts for the full contribution of the finite contact
orders, with no logarithmic loss. If the flat subspace were nonzero,
the projection of \(\I(c(t))\) onto it would have radius bounded away
from zero, contradicting the choice of the fixed point.

\subsection{From one face to the boundary}
We first locate a common face for forward and backward translates and
find a zero of \(V\) there. The local argument makes this entire face of
finite type. An identity for the Gromov product then shows that the
same translates send every boundary point outside the face arbitrarily
close to it. Smooth boundary extension and invariance of type finish
the proof. The final section applies the Bedford--Pinchuk theorem and
gives the reverse implication of Theorem~\ref{main} explicitly.

\begin{example}[The role of global smoothness]\label{localexample}
The bounded convex domain
\[
 \left\{(u,w)\in\C^2:\ \im w>0,\quad |u|^2+\frac{|w|^2}{\im w}<1\right\}
\]
becomes \(\{\im\tau>1/(1-|u|^2),\ |u|<1\}\) under \(\tau=-1/w\).
Convexity follows from that of \((s,y)\mapsto y+s^2/y\) for \(y>0\).
All \((u,0)\) with \(|u|<1\) are orbit accumulation points. The boundary
is smooth near each of them and contains a disc through it. Smoothness
fails at the edge \(|u|=1,\ w=0\). In our proof, moving to the edge of a
family of boundary discs is precisely what produces the required zero.
\end{example}
\noindent\textbf{AI disclaimer.}
The proof presented here emerged from discussions with the AI models
Claude~Opus~5.6 (Anthropic) and GPT-6.3~Astra (OpenAI).
GPT-6.3~Astra generated most of the proof.
We are currently writing a human-authored version of the manuscript.
\par\medskip
\section{Metric and volume estimates on convex domains}\label{prelim}
In this section \(D\subset\C^N\) is convex and contains no complex affine
line. It may be unbounded. All volumes are real Lebesgue volumes in the
indicated complex vector spaces. Constants in \(\lesssim\) and \(\asymp\)
are independent of the limiting parameter.

\subsection{Balanced sets and supporting functions}
Write \(\kappa_D,K_D\) for the infinitesimal Kobayashi metric and its
integrated distance, normalized on \(\Hh=\{\im w>0\}\) by
\begin{equation}\label{hyp}
 \kappa_{\Hh}(z;v)=\frac{|v|}{2\im z},\qquad
 K_{\Hh}(z,w)=\arsinh\frac{|z-w|}{2\sqrt{\im z\,\im w}}.
\end{equation}
Both \(\frac12|\log(\im z/\im w)|\) and
\(\frac12|\log(|z|/|w|)|\) are lower bounds for \(K_{\Hh}(z,w)\), as
one sees by integrating along paths. Put
\[
 I_D(p)=\{v:p+\zeta v\in D\text{ for all }|\zeta|\le1\},\qquad
 m_D(p;v)=\inf\{r>0:v\in r I_D(p)\}.
\]
The open set \(I_D(p)\) is convex and balanced, meaning that
\(\zeta I_D(p)\subset I_D(p)\) for \(|\zeta|\le1\). It is bounded.
Indeed, otherwise a limit of normalized directions would give a complex
line in \(\overline D\), hence a parallel line in \(D\) by convexity.

Let \(D^*\) consist of all nonconstant complex affine functions
\(\ell:D\to\Hh\), extended affinely to \(\C^N\), and let \(\ell_0\)
denote the linear part. Separation by supporting half-spaces gives
\begin{equation}\label{gauge}
 m_D(p;v)=\sup_{\ell\in D^*}\frac{|\ell_0(v)|}{\im\ell(p)},\qquad
 \tfrac12 m_D(p;v)\le\kappa_D(p;v)\le m_D(p;v).
\end{equation}
The metric inequalities follow by projection to \(\Hh\) and by using
affine discs through \(p\), respectively.

\begin{lemma}\label{metric}
If \(K_D(p,q)\le R\), then
\[
 \ee^{-2R}I_D(p)\subset I_D(q)\subset\ee^{2R} I_D(p),
 \qquad m_D(p;q-p)\le\ee^{2R}-1 .
\]
In particular, closed \(K_D\)-balls are compact in \(D\), and every
holomorphic map \(\C\to D\) is constant.
\end{lemma}
\begin{proof}
For \(\ell\in D^*\), the ratio \(\im\ell(q)/\im\ell(p)\) lies between
\(\ee^{-2R}\) and \(\ee^{2R}\). By \eqref{hyp},
\[
 |\ell(q)-\ell(p)|\le 2\ee^R\sinh R\,\im\ell(p).
\]
Apply \eqref{gauge}. A closed metric ball is bounded and stays a positive
Euclidean distance from the boundary. The last assertion follows by
distance contraction since \(K_{\C}\) vanishes.
\end{proof}

\subsection{The Bergman kernel}
Write \(B_D(p)=\mathcal B_D(p,\bar p)\) for the diagonal of the Bergman
kernel. We include the estimates we use, cf.~\cite{NPZ}.

\begin{lemma}\label{berg}
With constants depending only on \(N\),
\begin{equation}\label{berg-est}
 B_D(p)\asymp \frac{1}{\vol I_D(p)},\qquad
 |\dt(\log B_D)_p(v)|\lesssim\kappa_D(p;v).
\end{equation}
\end{lemma}
\begin{proof}
The kernel at the center of the balanced domain \(p+I_D(p)\) is the
reciprocal of its volume, by averaging over rotations. Monotonicity
gives the upper bound.

For the other direction, take a boundary point \(x_1\) nearest to \(p\)
and write \(x_1=p+r_1e_1\), where \(e_1\) is a unit vector. Inductively
take \(x_j=p+r_je_j\) nearest to \(p\) on the boundary in the slice
\(p+\Span(e_1,\ldots,e_{j-1})^\perp\). These choices exist since no slice
of positive complex dimension is the full affine subspace. Choose
\(\ell_j\in D^*\) supporting \(D\) at \(x_j\), with \(\ell_j(x_j)=0\).
In the slice the supporting plane is tangent to the ball of radius
\(r_j\) about \(p\). Thus \((\ell_j)_0(e_i)=0\) for \(i>j\) and
\(|(\ell_j)_0(e_j)|=\im\ell_j(p)/r_j\). The triangular affine embedding
\((\ell_1,\ldots,\ell_N):D\to\Hh^N\) gives
\[
 B_D(p)\ge (4\pi)^{-N}\prod_j r_j^{-2}.
\]
The closed balanced convex hull of the \(r_je_j\) lies in
\(\overline{I_D(p)}\), so \(\vol I_D(p)\gtrsim\prod_j r_j^2\).

Finally, for \(z,z'\in p+\frac12 I_D(p)\), both \(I_D(z)\) and
\(I_D(z')\) contain \(\frac12 I_D(p)\). Thus Cauchy--Schwarz bounds
\(|\mathcal B_D(z,\overline{z'})|\) by \(C/\vol I_D(p)\).
For \(v\ne0\) apply Cauchy's estimates to
\[
 (\zeta,\xi)\longmapsto
 \mathcal B_D(p+\zeta v,\overline{p+\bar\xi v})
\]
on the bidisc of radius \(1/(2m_D(p;v))\). Differentiating on the
diagonal, dividing by the lower bound for \(B_D(p)\), and applying
\eqref{gauge} proves the assertion.
\end{proof}

\subsection{Limits of convex domains}
We use local Hausdorff convergence of closed convex sets, equivalently
local uniform convergence of their distance functions. The limit domain
is the interior of the limiting closed set. We record the compactness
facts needed in the two rescalings.

\begin{lemma}\label{normal}
Let \(D_j\) be convex domains containing \(p_*\) and suppose that for
fixed \(0<r<R\),
\begin{equation}\label{normbound}
 \ball{0}{r}\subset I_{D_j}(p_*)\subset\ball{0}{R}.
\end{equation}
A subsequence converges to a convex domain \(D\) containing \(p_*\)
and containing no complex affine line. Along this subsequence the
following statements hold.
\begin{enumerate}
\item Every compact subset of \(D\) is eventually contained in \(D_j\).
If \(p_j\to p\in D\) and \(v_j\to v\), then
\(m_{D_j}(p_j;v_j)\to m_D(p;v)\).
\item On compact subsets of \(D\), the distances \(K_{D_j}(p_*,\cdot)\)
are uniformly bounded. For every \(A<\infty\), the closed balls
\(\{K_{D_j}(p_*,\cdot)\le A\}\) lie in a fixed compact subset of \(D\)
for all sufficiently large \(j\).
\end{enumerate}
\end{lemma}
\begin{proof}
The distance functions are 1-Lipschitz and vanish at \(p_*\).
A locally uniform subsequential limit is the distance to its zero
set, as follows by taking limits of nearest points. That set is convex
and contains \(\ball{p_*}{r}\). A compact subset of its interior is
eventually contained in \(D_j\). Otherwise supporting half-spaces
separating missing points from \(D_j\) would give a limiting supporting
half-space through an interior point. Thus \(I_D(p_*)\) is bounded by
\eqref{normbound}. A complex line in \(D\) would yield a parallel line
through \(p_*\) by convexity.

To see the convergence of the gauges, take \(s>m_D(p;v)\). The compact
disc \(p+\overline\D v/s\) lies in \(D\) with a positive margin, giving
the upper limit. If a positive \(s<m_D(p;v)\) bounded the gauges from
above on a subsequence, the same disc would lie in \(\overline D\).
Shrinking it about \(p\) by a factor \(s/m_D(p;v)<\theta<1\) gives
a disc in \(D\), whence \(m_D(p;v)\le s/\theta<m_D(p;v)\).

For a compact subset of \(D\), its convex hull with \(p_*\) has a fixed
neighborhood in \(D_j\) for large \(j\). Integrate \eqref{gauge} on
segments. Conversely Lemma~\ref{metric} and \eqref{normbound} give a
uniform norm bound and a uniform positive interior radius for the
points in the stated balls. All their subsequential limits therefore
stay a fixed positive distance inside \(D\).
\end{proof}

\section{A translation group and its generator}\label{trans}
From now on \(\Om\subset\C^N\) is bounded and convex with \(C^\infty\)
boundary, \(o\in\Om\) is fixed and \(\Aut(\Om)\) is noncompact. Set
\(\delta(p)=\dist(p,\partial\Om)\). We will use
\begin{equation}\label{bdrydist}
 \K(o,p)=\tfrac12\log(1/\delta(p))+O(1).
\end{equation}
For the lower bound project to a supporting half-plane at a nearest
boundary point. For the upper bound use a tangent interior ball of
uniform radius there. The centers of these balls stay in a compact
subset of \(\Om\) and the radial distance in a ball gives the claimed
estimate.

\subsection{The geometric realization}
\begin{proposition}\label{frankel}
There exist an open convex set \(B\subset\C^{N-1}\), a convex function
\(G:B\to\R\), and a biholomorphism of \(\Om\) onto
\[
  \mathcal D=\{(\tau,\xi)\in\C\times B:\im\tau>G(\xi)\}.
\]
\end{proposition}
\begin{proof}
Zimmer \cite[Proposition~5.1]{Z2} explains how Frankel's rescaling
method \cite{Fr,Fr2} yields a one-parameter group under \(C^1\)
boundary regularity. We give the argument in a form that also exhibits the
translations with \(\im\zeta\ge0\).

Choose
\(\phi_j\in\Aut(\Om)\) with \(p_j=\phi_j(o)\to\partial\Om\). Such a
sequence exists by normal families. Indeed, if \(\phi_j(o)\) stays
in a compact subset then so does \(\phi_j^{-1}(o)\), by
Lemma~\ref{metric}. Along a common subsequence the maps and their inverses
converge to maps into \(\Om\) by the maximum principle applied to
supporting functions. The two limits are inverse to one another.

Define the complex affine maps \(A_j(z)=((\dt\phi_j)_o)^{-1}(z-p_j)\),
the domains \(D_j=A_j\Om\), and \(\Psi_j=A_j\circ\phi_j\). Since
\(\Psi_j(o)=0\) and \((\dt\Psi_j)_o=\id\), we have
\(\kappa_{D_j}(0;v)=\kap(o;v)\). By \eqref{gauge} the normalization
\eqref{normbound} holds at zero. Pass to a limit \(D\) as in
Lemma~\ref{normal}. The images under \(\Psi_j\) of each compact subset
of \(\Om\) lie eventually in a compact subset of \(D\), by invariance
of the distance. The same argument for the inverses uses the uniform
distance bound on compact subsets of \(D\). Montel's theorem and
passage to the limit in both compositions give a biholomorphism
\(\Om\to D\).

Let \(x_j\) be nearest to \(p_j\) on the boundary and
\(p_j=x_j+\delta_j n_j\), with \(n_j\) the inward unit normal.
A tangent interior ball of fixed radius \(r_0\) gives
\[
 x_j+\zeta\delta_j n_j\in\Om
 \quad\text{if}\quad |\zeta-r_0/\delta_j|<r_0/\delta_j .
\]
These discs eventually contain every compact subset of the right
half-plane. The linear part of \(A_j\) maps \(\delta_j n_j\) to \(e_j\)
with \(m_{D_j}(0;e_j)=1\), by the nearest-point property. Passing to
a subsequence gives \(e_j\to e\ne0\) and
\((\zeta-1)e\in\overline D\) for \(\re\zeta\ge0\).

A ray in a closed convex set gives a recession direction from every
point, by taking convex combinations with points tending to infinity
on the ray. Hence \(D+(s+it)e\subset D\) for \(s\ge0,\ t\in\R\).
Choose complex linear coordinates with \(e=(i,0)\). The nonempty
vertical fibers are upper half-planes, since \(D\) contains no complex
line. Projecting onto \(\xi\) gives \(B\) and taking the lower endpoint
of the imaginary parts in each fiber gives the convex function \(G\).
\end{proof}

\subsection{Height and displacement}
For \(\zeta\in\overline\Hh\) let \(T_\zeta\) be induced on \(\Om\) by
\((\tau,\xi)\mapsto(\tau+\zeta,\xi)\). For real \(t\), the maps \(T_t\)
form a group of automorphisms. Write \(V\) for the field corresponding
to \(\partial_\tau\), so that \(\partial_\zeta T_\zeta=V\circ T_\zeta\).
Define
\[
 H(p)=\frac{1}{2\kap(p;V(p))}.
\]

\begin{lemma}\label{height}
At the point corresponding to \((\tau,\xi)\), \(H=\im\tau-G(\xi)\).
In particular \(H\) is unbounded and \(H\circ T_t=H\) for \(t\in\R\).
Moreover,
\begin{align}
 \tfrac12\left|\log\frac{H(p)}{H(q)}\right|&\le\K(p,q),\label{heightineq}\\
 \K(T_t p,p)&=\arsinh\frac{|t|}{2H(p)}\qquad (t\in\R),\label{realorbit}\\
 \K(T_\zeta p,p)&\le\log(1+|\zeta|/H(p))
       \qquad(\zeta\in\overline\Hh),\label{complexorbit}\\
 \frac{1}{2H(p)}\ \le\ m_\Om(p;V(p))&\le\frac{1}{H(p)} .
 \label{HV}
\end{align}
\end{lemma}
\begin{proof}
Fix \(\xi_0\in B\). Take a complex linear functional \(\ell\) such that
\(G(\xi)\ge G(\xi_0)+\re\ell(\xi-\xi_0)\), using a subgradient.
The holomorphic map
\(\Pi(\tau,\xi)=\tau-i\ell(\xi-\xi_0)\) satisfies
\[
 \im\Pi(\tau,\xi)-G(\xi_0)\ge\im\tau-G(\xi)>0
\]
with equality on the fiber through \(\xi_0\). Thus \(\Pi\) is a left
inverse to the inclusion of that half-plane and the inclusion is
isometric for both Kobayashi metrics. This proves the formula for
\(H\) and \eqref{realorbit}. For \eqref{heightineq} use the fiber of
the point with smaller height, and project both points by \(\Pi\).
For complex time the exact distance is
\(\arsinh(|\zeta|/(2\sqrt{H(p)(H(p)+\im\zeta)}))\).
Use \(\arsinh(s/2)\le\log(1+s)\) for \(s\ge0\).
Finally \eqref{HV} is \eqref{gauge}.
\end{proof}

\subsection{Boundary regularity}
\begin{proposition}\label{regular}
The \(T_t\), \(t\in\R\), extend to smooth diffeomorphisms of \(\clO\).
The generator extends smoothly to \(\clO\) and
\(\partial_t T_t=V\circ T_t\) there. In particular a zero of \(V\)
on the boundary is fixed by the group.
\end{proposition}
\begin{proof}
We give the uniformity argument for the group parameter. By Boas and
Straube \cite{BS}, the Bergman projection \(\mathcal P\) is bounded
on \(W^s(\Om)\) for every nonnegative integer \(s\). A smoothly
bounded convex domain admits a smooth defining function plurisubharmonic
on the boundary. Near the boundary one may take the Minkowski functional
based at an interior point, minus one.

Fix a holomorphic polynomial \(\psi\). By Bell's construction
\cite{Be}, for any \(k\) there is \(\varphi\in C^\infty(\clO)\)
vanishing to order \(k\) on the boundary with \(\mathcal P\varphi=\psi\).
The transformation rule, with \(J_t=\det_{\C}\dt T_t\), reads
\[
 J_t(\psi\circ T_t)=\mathcal P\big(J_t(\varphi\circ T_t)\big).
\]
For \(|t|\le1\), \eqref{bdrydist} and the triangle inequality imply
\(\delta(T_t p)\asymp\delta(p)\) uniformly. Cauchy's estimates give
\(\norm{\dt^j T_t(p)}\le C_j\delta(p)^{-j}\) for \(j\ge1\).
A derivative of order \(j\le s\) of the product inside the projection
is \(O(\delta^{k-N-2j})\) when \(k>s\), by the product and chain rules.
Choose \(k>N+2s\). Boundedness of \(\mathcal P\) and Sobolev embedding,
applied with \(\psi=1,z_1,\ldots,z_N\) and arbitrarily large \(s\),
give uniform \(C^l(\clO)\) bounds on \(J_t\) and \(J_t T_t\) for
every \(l\). Since \(J_t(J_{-t}\circ T_t)=1\), the same holds for \(T_t\).

Compactness in each \(C^l\) using the next derivative and convergence
on the interior give \(T_t\to\id\) in \(C^l(\clO)\) as \(t\to0\).
The group law gives the extensions and continuity for every real time.
For sufficiently small \(r>0\), the smooth map
\(\Phi=r^{-1}\int_0^r T_t\,\dt t\) has invertible differential on
\(\clO\). Differentiating \(\Phi\circ T_s\) at \(s=0\) in \(\Om\)
gives
\[
 (\dt\Phi)_p V(p)=\frac{T_r(p)-p}{r}.
\]
This extends \(V\) smoothly. The integral identity
\(T_t=\id+\int_0^t V\circ T_s\,\dt s\) extends by continuity, and
uniqueness of the flow proves the last assertion.
\end{proof}

The field \(V\) is tangent to the boundary in the real sense. Its
Taylor jets at boundary points contain only holomorphic monomials,
since the Cauchy--Riemann equations and their derivatives extend by
continuity. We use only finite Taylor expansions.

\section{A boundary fixed point and its face}\label{dynamic}
For bounded strictly convex domains with \(C^1\) boundary and a suitable
translation model, Berteloot and Ninh Van Thu \cite[Theorem~1.1]{BN},
\cite[Theorem~1]{BN2} proved that all translation orbits converge to
a common boundary point as \(t\to\pm\infty\). For results excluding such parabolic
points of infinite type on certain domains in \(\C^2\), see
\cite[Theorem~1.2]{BN} and \cite{NC}. Here we need only a common
closed complex face along a subsequence (Proposition~\ref{orbitface}).

\subsection{Flat lines and discs}
At a boundary point \(x\) choose complex affine coordinates
\((z',w)\in\C^{N-1}\times\C\) centered at \(x\) with
\(\Om\subset\{\im w>0\}\). Near zero write
\begin{equation}\label{graph}
 \Om=\{\im w>f(\re w,z')\},\qquad
 0\le f(s,z')\le C(s^2+\norm{z'}^2).
\end{equation}
The function \(f\) is smooth and convex, with \(f(0)=0\) and \(\dt f_0=0\). Here \(L_x=\{w=0\}\).
In the vector space parallel to \(L_x\) define
\begin{align*}
 E_x&=\{v:f(0,\zeta v)=O(|\zeta|^k)\ \text{for every }k\},\\
 M_x&=\{v:x+\zeta v\in F_x\ \text{for all sufficiently small }|\zeta|\}.
\end{align*}
In the first line \(v\) is identified with its tangential coordinates.
The second space records affine complex discs centered at \(x\).

\begin{lemma}\label{flat}
The spaces \(M_x\) and \(E_x\) are complex linear and \(M_x\subset E_x\). The restriction
\(f(0,\cdot)|_{E_x}\) is flat at zero, and \(x\) has finite type exactly
when \(E_x=0\). If \(e\in F_x\), then \(F_e=F_x\) and \(E_e=E_x\).
Moreover, if \(M_x=0\) and \(p_j\to x\) from inside \(\Om\), then
\begin{equation}\label{shrink}
 \sup_{v\in\I(p_j)}\norm v\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
For tangential \(v_1,\ldots,v_l\) and small coefficients, convexity gives
\[
  f\left(0,\sum_i\zeta_i v_i\right)
   \le l^{-1}\sum_i f(0,l\zeta_i v_i).
\]
This proves the subspace and flatness assertions, including the case
where the right side vanishes.

For smooth convex boundaries, the equality of line type and
D'Angelo type was established by McNeal \cite{Mc}.
Boas and Straube \cite{BS2} gave an elementary geometric proof
in greater generality. For completeness, we include a short
argument based on convexity and Jensen's inequality.

Set \(r(z',w)=f(\re w,z')-\im w\).
Let \(h\) be a nonconstant holomorphic curve germ through the origin,
with \(h(\zeta)=v\zeta^m+O(|\zeta|^{m+1})\) and \(v\ne0\).
Suppose \(r\circ h=O(|\zeta|^q)\) for an integer \(q>m\).
The term of degree \(m\) in \(r\circ h\) is \(-\im(v_w\zeta^m)\),
so \(v_w=0\). Consider the probability measure
\[
  \dt\mu_m(\theta)=(1+\cos(m\theta))\,\frac{\dt\theta}{2\pi},
  \qquad 0\le\theta\le2\pi .
\]
For \(j\ge1\), the \(\mu_m\)-average of \(\ee^{ij\theta}\) is \(1/2\)
if \(j=m\) and zero otherwise. Thus the average of
\(h(\ee^{i\theta}\zeta)\) is \(v\zeta^m/2\in L_x\).
Since \(r|_{L_x}\ge0\), Jensen's inequality for the convex function
\(r\) gives, for small \(\zeta\),
\[
 0\le r\big(\tfrac12 v\zeta^m\big)
 =r\left(\int h(\ee^{i\theta}\zeta)\,\dt\mu_m(\theta)\right)
 \le\int r\big(h(\ee^{i\theta}\zeta)\big)\,\dt\mu_m(\theta)
 \le C_q|\zeta|^q .
\]
Since \(\eta=\zeta^m/2\) ranges over a neighborhood of zero, we obtain
\(r(\eta v)=O(|\eta|^{q/m})\). Taking \(q=\operatorname{ord}_0(r\circ h)\)
when finite and arbitrarily large otherwise shows that the line
\(\C v\) has contact order at least \(\operatorname{ord}_0(r\circ h)/m\).
This bound is automatic when the ratio is one. The reverse inequality
between the suprema holds because lines are regular holomorphic curves.

If the line orders are unbounded, take unit directions with orders
tending to infinity. Any subsequential limit belongs to \(E_x\) by
continuity of each finite jet. Conversely, every nonzero vector in
\(E_x\) gives a line of infinite order.

The supporting real hyperplane at \(x\) also supports at \(e\). Uniqueness
gives \(L_e=L_x\) and \(F_e=F_x\). On the projection of \(\Om\) set
\(f(s,z')=\inf\{y:(z',s+iy)\in\Om\}\). The common supporting plane
makes the vertical direction transverse along \([0,e]\), so this convex
lower graph is smooth near that segment, with \(f(0,e)=0\).
For \(v\in E_x\) and \(0<\lambda<1\),
\[
 0\le f(0,(1-\lambda)e+\lambda\zeta v)\le\lambda f(0,\zeta v).
\]
Thus all derivatives along the complex direction \(v\) vanish at the
intermediate points. Letting \(\lambda\downarrow0\) and using symmetry
proves \(E_e=E_x\).

If \eqref{shrink} fails, boundedness gives, after extraction, vectors
\(v_j\in\I(p_j)\) tending to \(v\ne0\). Then
\(x+\overline\D v\subset\clO\). Projection onto the supporting
half-plane forces its normal component to vanish, giving \(v\in M_x\).
\end{proof}

\subsection{Separation and the two ends of an orbit}
For \(p,q\in\Om\) put
\[
 (p\mid q)_o=\tfrac12\big(\K(o,p)+\K(o,q)-\K(p,q)\big).
\]
We give the separation argument in the smooth case of
\cite[Theorem~4.1(2)]{Z}.

\begin{lemma}\label{sep}
If \(p_j\to a\in\partial\Om\), \(q_j\to b\in\partial\Om\) and
\(F_a\ne F_b\), then \((p_j\mid q_j)_o\) is bounded.
\end{lemma}
\begin{proof}
The complex tangent planes at nearest boundary points to \(p_j,q_j\)
converge to \(L_a,L_b\). Their intersections with \(\clO\) in the limit
are disjoint by Lemma~\ref{flat}. By compactness, for some fixed \(r>0\)
and all large \(j\), the two open \(r\)-neighborhoods of the moving
planes are disjoint inside \(\clO\). Any path from \(p_j\) to \(q_j\)
meets their common exterior. Split the path at such a point.
Project each part to its supporting half-plane by an affine function
vanishing on the corresponding complex tangent plane and having linear
part of norm one. The modulus of the projection equals the distance to
that plane. The modulus bound following \eqref{hyp} gives
\[
  \K(p_j,q_j)\ \ge\
  \tfrac12\log\frac{r}{\delta(p_j)}
  +\tfrac12\log\frac{r}{\delta(q_j)}
\]
after taking the infimum of lengths. Use \eqref{bdrydist}.
\end{proof}

\begin{proposition}\label{orbitface}
There are \(t_j\to+\infty\) and a closed complex face \(F\) such that,
with \(g_j=T_{t_j}\),
\begin{enumerate}
\item both \(g_j o\) and \(g_j^{-1}o\) converge to points in \(F\),
\item \(\dist(g_j z,F)\to0\) for every \(z\in\clO\setminus F\),
\item \(V\) has a zero in \(F\).
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{realorbit} we may take a sequence with \(g_j o\to a\) and
\(g_j^{-1}o\to b\) on the boundary. Put
\(D(t)=\K(o,T_t o)=\arsinh(|t|/(2H(o)))\). Invariance gives
\[
 (g_j o\mid g_j^{-1}o)_o
    =D(t_j)-\tfrac12 D(2t_j)=\tfrac12\log t_j+O(1)\to\infty .
\]
Lemma~\ref{sep} gives \(F_a=F_b=:F\).
For \(p\in\Om\), the fixed distance \(\K(g_j p,g_j o)=\K(p,o)\)
forces all cluster points of \(g_jp\) to be in \(F\), by the same lemma.

Now let \(z\in\partial\Om\setminus F\). By Proposition~\ref{regular}
we can choose \(z_j\in\Om\) with \(\norm{z_j-z}<1/j\) and
\(\norm{g_jz_j-g_jz}<1/j\). Only continuity of each individual map
is needed here. By separation \((z_j\mid g_j^{-1}o)_o=O(1)\).
Expanding the product and using invariance gives the exact identity
\begin{equation}\label{transfer}
 (g_jz_j\mid g_j o)_o=\K(o,g_j o)-(z_j\mid g_j^{-1}o)_o .
\end{equation}
The right side tends to infinity. All cluster points of \(g_jz\)
therefore belong to \(F\), proving (ii).

Finally \(\norm{V(p)}\le C/H(p)\) by boundedness and \eqref{HV}.
For each \(p\in\Om\), choose a cluster point \(x_p\in F\) of \(g_jp\).
Then \(\norm{V(x_p)}\le C/H(p)\) by invariance of \(H\) and continuity
of \(V\). Let \(H(p)\to\infty\) and use compactness of \(F\).
\end{proof}

\subsection{Removing discs through a zero}
At any zero \(x\in\partial\Om\) use the coordinates of \eqref{graph} and
put \(q_y=(0,i/y)\) for \(y\) large. There is a constant \(c>0\) such that
\begin{equation}\label{smallbox}
 \{\norm{v'}\le cy^{-1/2},\ |v_w|\le c/y\}\subset\I(q_y),
 \qquad |v_w|\le1/y\quad(v\in\I(q_y)).
\end{equation}
The first inclusion follows from \eqref{graph} and the second estimate
from the supporting half-plane.

\begin{lemma}\label{weak}
If \(V(x)=0\), then \(c\sqrt y\le H(q_y)\le Cy\).
\end{lemma}
\begin{proof}
The upper bound follows from \eqref{heightineq}, \eqref{bdrydist} and
\(\delta(q_y)\asymp1/y\). For the lower bound first note
\(V(q_y)=O(1/y)\), so \eqref{smallbox} and \eqref{HV} give
\(H(q_y)\ge c>0\). The differential of \(T_t\) at zero is complex
linear and preserves the inner tangent half-space. On the quotient by
the complex tangent plane it acts by multiplication by \(\ee^{\alpha t}\)
for some \(\alpha\in\R\), by the group law. Consequently
\[
 (T_t q_y)_w=\ee^{\alpha t} i/y+O_t(y^{-2}).
\]
Project onto \(\Hh\) and use \eqref{complexorbit}. For every real \(t\),
\[
 \tfrac12|\alpha t|\le\limsup_{y\to\infty}\K(T_t q_y,q_y)
           \le\log(1+C|t|).
\]
Hence \(\alpha=0\), so \(\partial_w V_w(0)=0\) by the linearized flow.
We now have \(V_w(q_y)=O(y^{-2})\) and \(V'(q_y)=O(y^{-1})\), where
\(V'\) denotes the tangential components. Apply \eqref{smallbox} and
\eqref{HV} again.
\end{proof}

\begin{proposition}\label{goodzero}
The face \(F\) of Proposition~\ref{orbitface} contains \(x\) with
\(V(x)=0\) and \(M_x=0\).
\end{proposition}
\begin{proof}
Among the zeros in \(F\) choose \(x\) minimizing \(\dim M_x\).
Write \(M=M_x\), and assume \(M\ne0\). The compact convex set
\(S=F\cap(x+M)\) contains a relative neighborhood of \(x\) in \(x+M\),
by convexity and the definition of \(M_x\). Denote its interior there
by \(S^\circ\).

Use the normal vector \(n=(0,i)\) in the chart centered at \(x\).
The supporting real hyperplane is the same at every point of \(F\).
By compactness, \(S^\circ+n/y\subset\Om\) for all sufficiently large \(y\).
For \(p\in S^\circ\) we obtain
\[
 \K(p+n/y,x+n/y)\le K_{S^\circ}(p,x).
\]
Lemma~\ref{weak} and \eqref{heightineq} imply \(H(p+n/y)\to\infty\).
Thus \(V(p)=0\), and \(V=0\) on \(S\) by continuity.

Take \(x'\) on the relative boundary of \(S\). Write
\(x=\lambda x'+(1-\lambda)x''\) for \(x''\in S\) and \(0<\lambda<1\).
Every disc in \(F\) centered at \(x'\) gives, by this convex combination,
a parallel disc centered at \(x\). Thus \(M_{x'}\subset M\).
Equality would make \(x'\) an interior point of \(S\), by the same
convexity argument. This contradicts minimality.
\end{proof}

For certain hypersurfaces in \(\C^2\), Kim and Ninh Van Thu
\cite[Theorem~3]{KN} showed that a tangent holomorphic vector field
germ vanishing at the infinite-type point is zero or generates rotations.
For our translation generator \(V\), smooth up to \(\partial\Om\),
infinite-order contact at a zero forces a centered affine complex
disc in the boundary (Sections~\ref{scale}--\ref{curve}).

\begin{proposition}[Local finite type]\label{local}
If \(x\in\partial\Om\) satisfies \(V(x)=0\) and \(M_x=0\), then \(E_x=0\).
\end{proposition}

\section{The normal component at a boundary zero}\label{scale}
Fix \(x\) as in Proposition~\ref{local}, set \(x=0\) in
\eqref{graph}, and write \(V=(V',V_w)\). We first prove
\begin{equation}\label{normalgoal}
 \gamma:=\tfrac12\partial_w^2V_w(0)>0,\qquad H(q_y)\asymp y.
\end{equation}
The positivity is a consequence of the direction of complex time in
the translation model.

\subsection{Passing complex-time flows to a limit}
For a convex domain \(D\) containing no complex affine line, consider a
holomorphic field \(Y\) with the following property. For each \(p\in D\)
the solution \(S_\zeta(p)\) of
\(\partial_\zeta S_\zeta=Y(S_\zeta)\), \(S_0(p)=p\), is defined in \(D\)
for \(\zeta\in\overline\Hh\), locally holomorphic also at real times, and,
putting \(A=(1+2|\zeta|m_D(p;Y(p)))^2\), satisfies
\begin{equation}\label{preserve}
 m_D(p;S_\zeta(p)-p)\le A-1,\qquad
 I_D(p)\subset A I_D(S_\zeta(p)).
\end{equation}
This formulation uses only affine discs. By \eqref{complexorbit},
\eqref{HV} and Lemma~\ref{metric}, \(V\) has this property. It is
preserved by positive rescaling of time and by complex affine changes
of coordinates.

\begin{lemma}\label{flowlimit}
Suppose \(D_j\to D\) as in Lemma~\ref{normal}. If \(Y_j\) on \(D_j\)
have the stated property and converge locally uniformly on \(D\) to \(Y\),
then \(Y\) has the property. If \(Y\) and \(-Y\) both have it, \(Y=0\).
\end{lemma}
\begin{proof}
Fix \(p\in D\) and restrict time to a closed upper half-disc of arbitrary
finite radius centered at zero. The numbers \(m_{D_j}(p;Y_j(p))\)
are bounded by Lemma~\ref{normal}. For this fixed \(p\), the sets
\(I_{D_j}(p)\) contain a fixed ball and are bounded uniformly by
Lemmas~\ref{normal} and \ref{metric}. The first estimate in
\eqref{preserve} bounds the solution points in norm. The second keeps
a ball of fixed positive radius about each solution point inside
\(D_j\). As in Lemma~\ref{normal}, all these points eventually belong
to a compact subset of \(D\).

On that compact set the fields are uniformly bounded. The solutions
are therefore equicontinuous in time on the closed half-disc.
Any uniform subsequential limit is holomorphic in the open half-disc.
For any real \(a\) in the interval, integration along segments and
passage to the limit give
\[
 S_\zeta(p)-S_a(p)=(\zeta-a)\int_0^1 Y(S_{a+s(\zeta-a)}(p))\,\dt s.
\]
Near \(a\), uniqueness along each segment identifies this limit with the
local holomorphic solution through \(S_a(p)\). This gives continuation
across the real interval. Uniqueness with \(a=0\) gives consistency for
increasing radii. The estimates pass to the limit by
gauge convergence, writing the inclusion as
\(m_{D_j}(S_\zeta^{(j)}(p);v)\le A_j m_{D_j}(p;v)\) for every \(v\).

If \(-Y\) also has the property, reversing its time gives the solution
for \(Y\) in the lower half-plane. The solutions agree across the real
line by uniqueness, yielding an entire curve in \(D\). It is constant by
Lemma~\ref{metric}, so \(Y(p)=0\) for each \(p\).
\end{proof}

\subsection{Rescaling about the normal}
Take any \(y_j\to\infty\), and put \(S_y=\{v':(v',0)\in\I(q_y)\}\).
Choose complex linear isomorphisms \(\Lambda_j\) on \(\C^{N-1}\) with
\[
 \ball{0}{1}\subset\Lambda_j S_{y_j}\subset\ball{0}{N}.
\]
For example, maximize the absolute determinant of \(N-1\) columns in
\(\overline{S_{y_j}}\). In this basis the coordinates of each vector in
\(\overline{S_{y_j}}\) have modulus at most one by maximality, and the
closed balanced convex hull of the columns is the closed unit \(\ell^1\)-ball.
A scalar dilation by \(\sqrt{N-1}\) suffices. By \eqref{smallbox} and
\eqref{shrink},
\begin{equation}\label{Lambda}
 \norm{\Lambda_j}\lesssim y_j^{1/2},
 \qquad \norm{\Lambda_j^{-1}}\longrightarrow0.
\end{equation}
Let
\[
 A_j(z',w)=(\Lambda_j z',y_jw),\quad
 \Om_j=A_j\Om,\quad \widehat q=(0,i)=A_jq_{y_j}.
\]
The sets \(I_{\Om_j}(\widehat q)\) contain a fixed ball, since they
contain fixed tangential and normal balls in the complementary
subspaces. They are also uniformly bounded. Indeed, for
\(v\in I_{\Om_j}(\widehat q)\) one has \(|v_w|\le1\), and
\[
 m_{\Om_j}(\widehat q;(v',0))
 \le m_{\Om_j}(\widehat q;v)+m_{\Om_j}(\widehat q;(0,v_w))\le C .
\]
The tangential normalization now bounds \(v'\).

By Lemma~\ref{normal} pass to a limit \(\widehat\Om\) containing no
complex affine line. It lies in \(\{\im w>0\}\). By \eqref{graph},
\(\{0\}\times\Hh\subset\overline{\widehat\Om}\).
The recession argument of Proposition~\ref{frankel} gives
\[
 \widehat\Om+(0,\zeta)\subset\widehat\Om
 \quad(\im\zeta\ge0).
\]
In particular real translations in \(w\) are automorphisms. The fiber
through \(\widehat q\) is the entire upper half-plane, since the closure
contains the closed half-plane on this axis and \(\widehat q\) is an
interior point. Indeed any point of the open half-plane is a strict
convex combination of \(\widehat q\) and a point of the closed half-plane.

Put \(H_j=H(q_{y_j})\) and \(V_j=H_j(A_j)_*V\). Then
\[
 \kappa_{\Om_j}(p;V_j(p))=\frac{H_j}{2H(A_j^{-1}p)}
 \le\tfrac12\exp(2K_{\Om_j}(p,\widehat q)),\qquad
 \kappa_{\Om_j}(\widehat q;V_j(\widehat q))=\tfrac12 .
\]
By Lemmas~\ref{normal} and \ref{metric} and \eqref{gauge}, the fields
are bounded uniformly on compact sets, and
\(\norm{V_j(\widehat q)}\) is bounded away from zero. After extraction,
\(V_j\to W\) locally uniformly, \(W(\widehat q)\ne0\), and
\(H_j/y_j\to\beta\ge0\), with \(\beta<\infty\) by Lemma~\ref{weak}.
The limit has the flow property of Lemma~\ref{flowlimit}.

\subsection{The quadratic coefficient}
Since \(A_j^{-1}\to0\) uniformly on bounded sets, differentiation gives
\[
 \partial_w^2 V_j=
 \left(
 \frac{H_j}{y_j^2}\Lambda_j\big((\partial_w^2 V')\circ A_j^{-1}\big),
 \frac{H_j}{y_j}(\partial_w^2V_w)\circ A_j^{-1}
 \right)
 \ \longrightarrow\ (0,2\beta\gamma)
\]
locally uniformly by \eqref{Lambda}. Every nonempty vertical fiber is
connected. Consequently there are holomorphic functions \(W_0,W_1\)
on the projection of \(\widehat\Om\), with values in \(\C^N\), such that
\begin{equation}\label{Wform}
 W(z',w)=W_0(z')+wW_1(z')+\beta\gamma w^2 e_w,\qquad W_0(0)=0.
\end{equation}
For the last identity expand \(V(0,w/y_j)\) at zero. On the axis the
tangential part of \(V_j\) is \(w(H_j/y_j)\Lambda_j\partial_w V'(0)
+O(H_j\norm{\Lambda_j}/y_j^2)\) for fixed \(w\), and the last component
is \((H_j/y_j)\gamma w^2+O(H_j/y_j^2)\), since \(\partial_wV_w(0)=0\).
The remainders vanish and evaluation at \(w=i\) gives convergence of
the linear coefficient.

For \(r\in\R\), \(W^r(z',w)=W(z',w+r)\) has the same flow property.
If \(\beta\gamma=0\), then \(W^r/|r|\to\pm W_1\) locally uniformly
as \(r\to\pm\infty\). Apply Lemma~\ref{flowlimit} on the fixed domain
\(\widehat\Om\) to deduce \(W_1=0\). This contradicts
\(W(\widehat q)\ne0\) by \eqref{Wform}. Hence \(\beta\gamma\ne0\).

Now \(W^r/r^2\to\beta\gamma e_w\) as \(r\to+\infty\). The flow of this
constant field stays in \(\widehat\Om\subset\{\im w>0\}\) for all
\(\zeta\in\overline\Hh\). Thus \(\im(\beta\gamma\zeta)\ge0\) for every
such \(\zeta\), forcing \(\beta\gamma\) to be positive real. In particular
\(\gamma>0\). Since the original sequence was arbitrary, a sequence with
\(H(q_y)/y\to0\) is impossible. This proves \eqref{normalgoal}.

\begin{remark}
Real translations of the \(w\)-coordinate give the conjugate fields
\(W^r\) above. The entire upper half-plane of flow times is used to
exclude the simultaneous occurrence of \(W_1\) and \(-W_1\) and to
determine the sign of \(\gamma\).
\end{remark}

\section{Contact orders and the volume of balanced sets}\label{volume}
We give a local estimate uniform in the center of the balanced set.
It will be applied at points approaching the boundary tangentially.

\subsection{Coordinates adapted to the line orders}
Continue to use \eqref{graph} at zero. For \(v\ne0\) in \(\C^{N-1}\)
let \(n(v)\) be the vanishing order at zero of
\(\zeta\mapsto f(0,\zeta v)\), allowing \(+\infty\). A finite order is
even and at least two by nonnegativity. The sets
\[
  \{0\}\cup\{v:n(v)\ge l\},\qquad l=1,2,\ldots,
\]
are decreasing complex subspaces by convexity, as in Lemma~\ref{flat}.
They eventually stabilize at \(E=E_0\). Choose orthogonal complements
at the jumps of this filtration and orthonormal bases in them. Write
\[
 z'=(u,v)\in\C^k\times\C^d,\qquad
 k=\dim_\C E,\quad d=N-1-k,\quad E=\{v=0\}.
\]
Order the finite directions \(e_{v_j}\) by increasing contact order,
and set
\begin{equation}\label{orders}
 n_j=n(e_{v_j}),\qquad 2\le n_1\le\cdots\le n_d,\qquad
 \nu=\sum_{j=1}^d\frac{2}{n_j}.
\end{equation}
Empty sums are zero and empty coordinate blocks are omitted. Every
nonzero direction in \(\Span(e_{v_1},\ldots,e_{v_j})\) has order at most
\(n_j\). This follows because the span is disjoint, except at zero,
from the subspace of directions of order \(>n_j\).

For every positive integer \(M\), near zero we have
\begin{equation}\label{fbound}
 f(s,u,v)\le C\left(s^2+\sum_{j=1}^d|v_j|^{n_j}\right)
                 +C_M\norm{u}^M.
\end{equation}
Indeed, write a point as the average of its suitably dilated coordinate
components, keeping \(u\) as one block. Apply convexity, the one-variable
Taylor bounds on each finite line, and flatness on \(E\).

\subsection{A uniform bound on sections}
Set
\[
 \psi(u,v,w)=f(\re w,u,v)-\im w,\qquad
 \rho(q)=-\psi(q),\qquad
 r_E(q)=\sup\{\norm{h_u}:h\in\I(q)\}.
\]
The function \(\rho\) measures vertical height in the graph chart.
Whenever \(k=0\) we omit the factor involving \(r_E\).

\begin{proposition}\label{upper}
For every \(q\in\Om\) sufficiently close to zero,
\begin{equation}\label{upvol}
   \vol\I(q)\le C\,r_E(q)^{2k}\rho(q)^{2+\nu}.
\end{equation}
\end{proposition}
\begin{proof}
Consider the flag of complex subspaces
\[
 U_0=\C e_w,\qquad
 U_j=\Span(e_w,e_{v_1},\ldots,e_{v_j})\quad(1\le j\le d),
 \qquad n_0=1 .
\]
For \(0\le j\le d\), we claim
\begin{equation}\label{flags}
  \sup\{\norm h:h\in\I(q)\cap U_j\}\le C\rho(q)^{1/n_j}.
\end{equation}
Fix \(j\) and put \(n=n_j\). For any unit vector \(e\in U_j\) the
function \(\psi(\zeta e)\) has order at most \(n\). This is clear when
the normal component is nonzero and follows from the filtration otherwise.
Write \(P_l(q,e;\zeta)\) for the real homogeneous part of degree \(l\)
in \(\zeta,\bar\zeta\) of the Taylor expansion of \(\psi(q+\zeta e)\).
By compactness of the unit sphere of \(U_j\) and continuity of the jets,
\[
  \max_{1\le l\le n}\sup_{|\zeta|\le1}|P_l(q,e;\zeta)|\ge c_j>0
\]
uniformly for \(q\) close to zero.

On polynomials of degree at most \(n\), projection to each homogeneous
part is bounded for the supremum norm on \(\overline\D\). It follows
that \(\sum_{l=1}^n r^l P_l(q,e;\cdot)\) has supremum norm at least
\(c'_j r^n\) for \(0<r<1\). Absorbing the uniform \(O(r^{n+1})\)
remainder gives, for some fixed \(r_0>0\),
\begin{equation}\label{oscil}
 \sup_{|\zeta|\le1}|\psi(q+r\zeta e)-\psi(q)|
       \ge c''_j r^n\qquad(0<r\le r_0).
\end{equation}
Choose \(r_0\) small enough to stay within the convex graph chart.
If also \(re\in\I(q)\), then both \(q\pm r\zeta e\) belong to \(\Om\).
Convexity of \(\psi\) implies
\[
 2\psi(q)\le\psi(q+r\zeta e)\le0.
\]
Thus the left side of \eqref{oscil} is at most \(\rho(q)\).
For a longer disc one first applies the estimate with radius \(r_0\),
which is impossible once \(q\) is sufficiently close to zero.
This proves \eqref{flags}.

For any bounded centrally symmetric convex set the central section
has the largest volume among parallel sections. Indeed the midpoint
set of two opposite sections lies in the central one, and the assertion
follows from Brunn--Minkowski. Project \(\I(q)\) first onto the \(u\)
space. Fubini bounds its volume by \(C r_E(q)^{2k}\) times the volume
of the central section in \(U_d\). For \(j=d,\ldots,1\), project the
section in \(U_j\) onto \(v_j\). By \eqref{flags} this projection has
area at most \(C\rho(q)^{2/n_j}\), and its central fiber is the section
in \(U_{j-1}\). Finally the section in \(U_0\) has area at most
\(C\rho(q)^2\). Multiplication gives \eqref{upvol}.
\end{proof}

The estimates in \eqref{flags} concern successive sections. We do not
need bounds of the same size for all coordinate projections of
\(\I(q)\) simultaneously. In particular \eqref{upvol} incurs no loss
depending on the tangential displacement of \(q\).

\section{A comparison curve of prescribed height}\label{curve}
We prove Proposition~\ref{local}. By \eqref{normalgoal} we may replace
\(V\) by \(V/\gamma\) and \(T_\zeta\) by \(T_{\zeta/\gamma}\), with the
corresponding change of \(H\). Thus \(\gamma=1\).
We shall use the coordinates of \secname{volume} in a second grouping.
Write \(z'=(a,b)\), where \(a\) consists of the \(v_j\) with \(n_j=2\)
and \(b\) consists of \(u\) and the \(v_j\) with \(n_j\ge4\). We write
\(f(s,a,b)\) in this order.

\subsection{The jets needed on the slice}
\begin{lemma}\label{jet}
On \(b=0\), with \(l=\norm a+|w|\), we have
\begin{align}
 V_w(a,0,w)&=w^2+C_3(a,w)+O(l^4),\label{wjet}\\
 V_a(a,0,w)&=wAa+Bw^2+O(l^3),\label{ajet}\\
 V_b(a,0,w)&=O(l^2),\label{bjet}\\
 \Div V(a,0,w)&=\lambda w+O(l^2).\label{divjet}
\end{align}
Here \(C_3\) is a homogeneous holomorphic cubic, \(A\) is a constant
matrix, \(B\) a constant vector, \(\lambda\in\C\), and \(\Div V\) is the
complex trace of \(\dt V\).
\end{lemma}
\begin{proof}
Let \(r\downarrow0\) and \(q=(rZ,r^2 W)\) with \((Z,W)\) in a fixed
small neighborhood of \((0,i)\). By \eqref{smallbox},
\(q\in q_{r^{-2}}+\frac12\I(q_{r^{-2}})\), so
\(\K(q,q_{r^{-2}})\) is bounded by comparison with an affine disc.
By \eqref{normalgoal} and \eqref{heightineq}, \(H(q)\gtrsim r^{-2}\).
Equations \eqref{HV} and Lemma~\ref{metric} give
\(c r^{-2}V(q)\in\I(q_{r^{-2}})\) for a fixed small \(c>0\).
Using \eqref{smallbox} and \eqref{shrink} yields
\begin{equation}\label{jetforce}
  V_w(rZ,r^2W)=O(r^4),\qquad V'(rZ,r^2W)=o(r^2).
\end{equation}

Give \(z'\) degree one and \(w\) degree two for this calculation.
Compare powers of \(r\) in the Taylor polynomials on the indicated
open set of \((Z,W)\). Each coefficient of a forbidden power vanishes
as a polynomial. Thus \(V_w\) has no monomial of weighted degree less
than four and \(V'\) none of weighted degree at most two.
The only ordinary quadratic term in \(V_w\) is \(w^2\), and the
quadratic terms in \(V'\) all contain \(w\). This proves the first
three expansions. For the last one differentiate the full jet before
restricting to \(b=0\). The absence of \(wz'_j\) in \(V_w\) and of
pure tangential quadratics in \(V'\) leaves only a multiple of \(w\)
in the linear part of the divergence.
\end{proof}

\subsection{Correcting the velocity}
A velocity error of order \(t^{-2}\) in a direction of radius
\(t^{-1}\) could have infinite Kobayashi length. In the block \(b\),
Lemma~\ref{lower} gives a radius of at least \(c_\sigma t^{-1/2-\sigma}\)
for each \(0<\sigma<1/4\), which suffices for integrability.

Choose a vector polynomial \(p(\tau)\) and a real polynomial \(q(\tau)\)
in a real variable \(\tau\) solving
\begin{equation}\label{poly}
 \dot p=(I-A)p+B,\qquad \dot q=\re C_3(p,-1).
\end{equation}
There is no prescribed initial value. To verify existence set \(J=I-A\)
and split the vector space into the generalized zero eigenspace of
\(J\) and an invariant complement on which \(J\) is invertible.
Write \(B=B_0+B_1\) accordingly. On the complement take the constant
solution \(-J^{-1}B_1\). On the generalized zero eigenspace use
\(\int_0^\tau \exp((\tau-s)J)B_0\,\dt s\), a polynomial by nilpotence.
The second equation now requires only a polynomial primitive. If
\(a\) is absent only the scalar equation remains.

For sufficiently large \(t\) set \(\tau=\log t\) and define
\begin{equation}\label{construct}
 \begin{aligned}
 a(t)&=t^{-1}p(\tau),& s(t)&=-t^{-1}+t^{-2}q(\tau),\\
 w(t)&=s(t)+i\big(f(s(t),a(t),0)+t^{-2}\big),&
 c(t)&=(a(t),0,w(t)).
 \end{aligned}
\end{equation}
The curve lies in \(\Om\), tends to
zero and satisfies \(\rho(c(t))=t^{-2}\) exactly. We use \(L\) for a
factor of the form \((1+\log t)^C\), with \(C\) allowed to increase in
successive estimates. By \eqref{graph}, \(w(t)=-t^{-1}+O(t^{-2}L)\).

\begin{lemma}\label{errors}
Along \eqref{construct} we have
\begin{align}
 a'-V_a(c)&=O(t^{-3}L),\qquad V_b(c)=O(t^{-2}L),\label{abres}\\
 w'-V_w(c)&=O(t^{-4}L),\label{wres}\\
 \Div V(c)&=-\lambda/t+O(t^{-2}L).\label{divcurve}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{poly} and \eqref{ajet},
\[
 a'=t^{-2}(-Ap+B)=V_a(c)+O(t^{-3}L).
\]
The estimates for \(V_b\) and \(\Div V\) follow directly from the jets.
For the real part of \(w\) we have
\[
 s'=t^{-2}+t^{-3}(-2q+\re C_3(p,-1))
              =\re V_w(c)+O(t^{-4}L).
\]
Indeed \((\im w)^2=O(t^{-4}L)\), and evaluating the cubic at
\((a,w)\) instead of \(t^{-1}(p,-1)\) costs \(O(t^{-4}L)\).

For the imaginary part write \(c^*=(a,0,w-it^{-2})\in\partial\Om\)
and \(V^*=V(c^*)\). The real Hessian of \(f\) at zero is positive
semidefinite. Its restriction to the \(b\)-space vanishes by
\eqref{fbound}, so the mixed entries with that space also vanish.
At \((s,a,0)\), using real differentials in the two blocks, we get
\begin{equation}\label{fg}
 |f_s|+\norm{D_a f}=O(t^{-1}L),\qquad \norm{D_b f}=O(t^{-2}L).
\end{equation}
All components of \(V\) have vanishing first jet at zero by
\eqref{jetforce}. Hence moving from \(c^*\) to \(c\) changes \(V\)
by \(O(t^{-3}L)\). Tangency on the boundary gives
\[
 \im V_w^*= f_s\re V_w^*+ D_a f[V_a^*]+D_b f[V_b^*].
\]
Differentiate \(\im w=f(s,a,0)+t^{-2}\), and subtract this identity.
The terms involving \(s'-\re V_w^*\) and \(a'-V_a^*\) are
\(O(t^{-4}L)\) by \eqref{fg}. The same holds for \(D_bf[V_b^*]\).
It follows that
\begin{equation}\label{heightder}
 (\im w)'=\im V_w^*-2t^{-3}+O(t^{-4}L).
\end{equation}
Along the vertical segment from \(c^*\) to \(c\), the Cauchy--Riemann
equations and the Taylor jet of \(V_w\) give
\[
 \partial_{\im w}\im V_w=\re\partial_w V_w=-2/t+O(t^{-2}L).
\]
Integration over the segment of length \(t^{-2}\) gives
\(\im V_w(c)=\im V_w^*-2t^{-3}+O(t^{-4}L)\). The term of order
\(t^{-3}\) thus cancels in \eqref{heightder}, proving \eqref{wres}.
\end{proof}

\subsection{The cost of the velocity error}
\begin{lemma}\label{lower}
For each \(0<\sigma<1/4\) and all sufficiently large \(t\), the set
\(\I(c(t))\) contains the product
\begin{equation}\label{innerproduct}
 \norm{\Delta u}\le t^{-\sigma},\qquad
 |\Delta v_j|\le t^{-2/n_j-\sigma}\quad(1\le j\le d),\qquad
 |\Delta w|\le\tfrac14t^{-2}.
\end{equation}
In particular, for \(t_0\) sufficiently large,
\begin{equation}\label{integrable}
 \int_{t_0}^\infty\kap(c(t);c'(t)-V(c(t)))\,\dt t<\infty .
\end{equation}
\end{lemma}
\begin{proof}
Let \(X=(s(t),a(t),0)\) be the arguments of \(f\) and let \(h\) denote
the corresponding increment \((\re\Delta w,\Delta a,\Delta b)\) in
the same ordering. Take \(\theta=t^{-\sigma/2}\). All coordinates of
\(X+h/\theta\) tend uniformly to zero. At that point \eqref{fbound}
gives
\[
  f(X+h/\theta)\le C_\sigma t^{-2}L.
\]
Indeed the \(a\)-coordinates are \(O(t^{-1}L)\), each other finite
coordinate has modulus at most \(t^{-2/n_j-\sigma/2}\), and one can
take \(M>4/\sigma\) in the flat block. The real normal coordinate is
\(O(t^{-1})\). Convexity and nonnegativity now give
\[
 f(X+h)-f(X)\le \theta\big(f(X+h/\theta)-f(X)\big)
      \le C_\sigma t^{-2-\sigma/2}L=o(t^{-2}).
\]
Since the curve has height \(t^{-2}\), the permitted change of
\(\im w\) leaves the point inside \(\Om\). The product is balanced, so
this proves the inclusion for every complex multiple of modulus at most
one as required.

In the block \(b\), each finite direction satisfies \(2/n_j\le1/2\).
Use one fixed \(\sigma\) in \eqref{innerproduct}. By Lemma~\ref{errors}
and \eqref{gauge}, the normal, quadratic and remaining blocks give
\[
 \kap(c;c'-V(c))\lesssim
 L\big(t^{-2}+t^{-2+\sigma}+t^{-3/2+\sigma}\big).
\]
Each term is integrable.
\end{proof}

\newpage
\subsection{Two ways to measure the volume}
\begin{proof}[Proof of Proposition~\ref{local}]
The transformation law for the diagonal Bergman kernel is
\[
 B_\Om(T_t p)\,|\det_{\C}(\dt T_t)_p|^2=B_\Om(p).
\]
Differentiate at \(t=0\) to obtain
\(\dt(\log B_\Om)_p(V(p))=-2\re\Div V(p)\). Along our curve,
Lemma~\ref{berg} yields
\[
 \left|\frac{\dt}{\dt t}\log B_\Om(c(t))+2\re\Div V(c(t))\right|
 \le C\kap(c(t);c'(t)-V(c(t))).
\]
Put \(\Theta=2\re\lambda\). By \eqref{divcurve} and \eqref{integrable}
the derivative of \(\log B_\Om(c(t))-\Theta\log t\) is absolutely
integrable. This difference has a finite limit. In particular
\begin{equation}\label{rigidpower}
 \vol\I(c(t))\asymp t^{-\Theta}.
\end{equation}

The product in \eqref{innerproduct} gives, for every
\(0<\sigma<1/4\),
\[
 \vol\I(c(t))\gtrsim_\sigma
     t^{-4}\prod_{j=1}^d t^{-4/n_j-2\sigma}\,t^{-2k\sigma}
     =t^{-4-2\nu-2(N-1)\sigma}.
\]
The curve and \(\Theta\) were fixed before \(\sigma\) was introduced.
Compare with \eqref{rigidpower} first for each fixed \(\sigma\), then
let \(\sigma\downarrow0\) to obtain
\begin{equation}\label{powerineq}
 \Theta\le4+2\nu .
\end{equation}
If \(k>0\), Proposition~\ref{upper} and \(\rho(c(t))=t^{-2}\) give
\[
 c_0t^{-\Theta}\le\vol\I(c(t))
    \le C r_E(c(t))^{2k}t^{-4-2\nu}
    \le C r_E(c(t))^{2k}t^{-\Theta}.
\]
Thus \(r_E(c(t))\) is bounded away from zero. This contradicts
\eqref{shrink} since \(c(t)\to0\) and \(M_0=0\). We conclude that
\(k=0\), as claimed.
\end{proof}

\begin{remark}
By \eqref{integrable}, \(T_{-t}c(t)\) has finite Kobayashi length,
so it converges to \(p\in\Om\) by Lemma~\ref{metric}. Thus
\(\K(c(t),T_t p)\to0\). When \(k=0\) the volume comparison gives
\(\Theta=4+2\nu\). For \(k>0\) a logarithmic loss in \eqref{upvol}
could conceal the decay of \(r_E(c(t))\).
\end{remark}

\newpage
\section{Global finite type and the classification}\label{conclude}
\begin{proof}[Proof of Theorem~\ref{finite}]
Take \(F\) and \(g_j\) from Proposition~\ref{orbitface}. Proposition~\ref{goodzero} supplies \(x\in F\) with \(V(x)=0\) and
\(M_x=0\). Proposition~\ref{local} gives \(E_x=0\). Lemma~\ref{flat}
now gives \(E_y=0\) at every \(y\in F\).

First, the infinite-type locus is closed.
If \(y_l\to y\) are infinite-type points, choose a unit vector
\(e_l\in E_{y_l}\) by Lemma~\ref{flat}. Along a convergent subsequence
\(e_l\to e\), every derivative at zero of
\(\zeta\mapsto r(y+\zeta e)\) vanishes by continuity, with \(r\) a
fixed defining function near \(y\). Thus \(y\) has infinite type.

Second, an automorphism extending smoothly to the boundary with smooth
inverse preserves the infinite-type locus. Indeed let \(h\) be such a
map and \(z\) an infinite-type point. Choose \(0\ne e\in E_z\).
In smooth local extensions one has \(r'\circ h=\alpha r\) near the
boundary, where \(r,r'\) are local defining functions at \(z,h(z)\)
and \(\alpha\) is smooth and nonvanishing there. The Taylor jet of
\(h\) is holomorphic and its linear term is invertible. For each
integer \(l\ge1\), apply the degree \(l\) Taylor polynomial of \(h\)
at \(z\) to \(z+\zeta e\). The resulting regular holomorphic curve
through \(h(z)\) has contact order at least \(l+1\), by the defining
function identity. This proves infinite type at \(h(z)\), and applying
the argument to the inverse proves invariance.

If there were an infinite-type point \(z\), it would lie outside \(F\).
Every \(g_jz\) would have infinite type by Proposition~\ref{regular}
and invariance. Proposition~\ref{orbitface}(ii) places every cluster
point of this sequence in \(F\), contradicting closedness of the
infinite-type locus. This proves finite type everywhere.
\end{proof}

\smallskip
\noindent\textbf{\color{navy}The classification.}
For \(\Om\) as in Theorem~\ref{main}, the equivalence is
\[
  \color{navy}
  \Aut(\Om)\ \text{is noncompact}
    \quad\Longleftrightarrow\quad
  \Om\ \text{is biholomorphic to a polynomial ellipsoid}.
\]
\begin{proof}[Proof of Theorem~\ref{main}]
Assume \(\Aut(\Om)\) is noncompact. By Theorem~\ref{finite}, the
bounded convex domain \(\Om\) has smooth boundary of finite type at
every point. The classification theorem of Bedford and Pinchuk
\cite{BP}, in the form recalled in \cite[Theorem~1.3]{Z}, gives a
biholomorphism of \(\Om\) onto an ellipsoid \eqref{ellipsoid}.
The positivity convention in \eqref{ellipsoid} is automatic here.
Indeed if \(P(z)\le0\) for some \(z\ne0\), then for a common multiple
\(M\) of the \(m_j\), the entire curve
\(\zeta\mapsto(0,(\zeta^{M/m_j}z_j)_j)\) lies in the ellipsoid, since
its polynomial value is \(|\zeta|^{2M}P(z)\). This contradicts
biholomorphism to a bounded domain.

Conversely, for real \(-1<r<1\) set
\[
 b_r(w)=\frac{w-r}{1-rw},\qquad
 h_r(w)=\frac{\sqrt{1-r^2}}{1-rw},\qquad
 \Phi_r(w,z)=\left(b_r(w),
             \big(h_r(w)^{1/m_j}z_j\big)_{j=1}^{N-1}\right).
\]
Use the logarithm of \(h_r\) on \(\D\) that is real at zero.
By the separate holomorphic and antiholomorphic weights,
\[
 1-|b_r(w)|^2-P\big((h_r(w)^{1/m_j}z_j)_j\big)
   =|h_r(w)|^2\big(1-|w|^2-P(z)\big).
\]
Thus \(\Phi_r\) preserves \(\calE_P\) with inverse \(\Phi_{-r}\), since
\(h_{-r}(b_r(w))h_r(w)=1\) with compatible branches. As \(r\uparrow1\),
\(\Phi_r(0,0)=(-r,0)\) tends to the boundary. This proves noncompactness
on \(\calE_P\) and hence on \(\Om\).
\end{proof}

\end{document}